\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,mathtools,microtype}
\usepackage[margin=29mm]{geometry}
\usepackage{enumitem,hyperref}
\hypersetup{colorlinks=true,linkcolor=blue,citecolor=blue,urlcolor=blue,
pdftitle={Canonical caps are determined by their conformal radii, which fill the strict support domain}}
\newcommand{\workbenchurl}{https://github.com/KokunoYumeto/combinatorial-geometry-and-topology-workbench}
\newcommand{\recordurl}{https://github.com/KokunoYumeto/mathematics-workbenches}
\newcommand{\R}{\mathbb R}
\newcommand{\C}{\mathbb C}
\newcommand{\D}{\mathbb D}
\newcommand{\PP}{\mathbb P}

\newcommand{\area}{\operatorname{Area}}
\newcommand{\grad}{\operatorname{grad}}

\newtheorem{maintheorem}{Theorem}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}

\newtheorem{example}[theorem]{Example}
\theoremstyle{remark}

\title{Canonical caps are determined by their conformal radii,\\
which fill the strict support domain\thanks{AI-produced. The results were found, proved and written by a run of GPT-6 Astra (OpenAI, ChatGPT Pro
mode) and checked before posting by Claude Opus~5.5 (Anthropic) at effort max; see the closing paragraph for
who proved, wrote and checked what. No human has checked this text. To the extent that any rights exist in it,
they are dedicated to the public domain under CC0~1.0.}}
\author{}
\date{6 December 2026}
\begin{document}
\maketitle
\begin{abstract}
Grothendieck's notes on conformal surgery ask how canonical caps depend on
geodesic boundary lengths and which tangent data arise by gluing their
boundary circles. Starting from Mondello's infinite-grafting theorem, we
prove that the logarithms of the full cap radii are global analytic
coordinates: their domain is exactly the intersection of the strict
support inequalities for disjoint pointed conformal disks. A positive
energy identity gives the symmetric positive definite Jacobian, and a
uniform area estimate proves surjectivity. The same estimate identifies
every diverging length limit with the weighted Jenkins--Strebel disks;
the weights are squared lengths, including limits with zero weights.
For every stable gluing graph we obtain the exact joint domain of edge
tensors and external cap radii. The image is proper, its inclusion in
the full nonzero tensor fiber is a homotopy equivalence, and the surgery
map is not proper to that unrestricted fiber. Explicit three-puncture
examples give sharp tensor bounds and the symmetric orange limit.
\end{abstract}

\section{Grothendieck's question and the three results}

Grothendieck's conformal-surgery notes compare the boundary-circle
parametrization of a pointed disk with the arclength parametrization
coming from the hyperbolic metric on its complement. They ask how
capping and gluing behave when the boundary lengths vary
\cite[cote~67, scans~65--68 and 75--81]{Grothendieck67}.
In a letter of 15~April 1984 to Lipman Bers, in the same cote, Grothendieck
expects that a system of admissible disks, the canonical caps of this paper, is
determined by its radii, and that the radii which occur are given by inequalities
$r_i<\rho_i$ for one fixed system $\rho$ \cite[cote~67, scans~018--019]{Grothendieck67}.
Theorem~\ref{thm-radius-domain} proves the first expectation. The second does
not hold: already on the three-marked sphere with two active ends the domain
$K$ is not a product, since $r_0r_1<1$ although each of the two radii takes all
values below~$4$ (Example~\ref{ex-radius-halfplanes}).

We determine the range of the numerical cap data and the resulting
geodesic-gluing data on every fixed stable normalization. These range
questions matter because a nonzero tangent tensor is a possible local
plumbing parameter, but need not arise from equal-length geodesic
gluing of the prescribed conformal components.

Let $X$ be a connected compact Riemann surface of genus $g$, with
distinct labelled points $P=\{p_1,\ldots,p_n\}$, where
\[
                 \kappa=2g-2+n>0.
\]
Fix a nonzero tangent frame at every marked point. Equivalently, fix
a local coordinate $z_i$ with $z_i(p_i)=0$ and with prescribed first
derivative; only that derivative is used. If $D$ is a pointed embedded
disk at $p_i$, its conformal radius $R(D)$ is the positive derivative
of its normalized map $\D\longrightarrow D$ in this frame.

Choose a nonempty active set $I\subset\{1,\ldots,n\}$. Ends outside
$I$ remain cusps. Given $x=(x_i)_{i\in I}>0$, put
\begin{equation}\label{eq-radius-variables}
             \lambda_i=\sqrt{x_i},\qquad \ell_i=2\pi\lambda_i.
\end{equation}
Infinite grafting attaches a flat half-infinite cylinder of
circumference $\ell_i$ to each geodesic boundary of a hyperbolic core.
After filling the cylinder end by one point, its interior is a
\emph{full canonical cap}. Mondello's theorem gives a unique marked
core whose grafted conformal surface is the prescribed $(X,P)$,
for every length vector \cite[Theorem~5.4, p.~660]{Mondello}.
Denote these cap domains, their radii, and their logarithms by
\[
 D_i(x),\qquad r_i(x)=R(D_i(x)),\qquad F_i(x)=\log r_i(x).
\]
In particular, no arbitrary truncation of a cylinder enters $r_i$.

For $a=(a_i)_{i\in I}\geq0$, define
\begin{equation}\label{eq-radius-support}
 H(a)=\sup_{(\Omega_i)}\sum_{i\in I}a_i\log R(\Omega_i),
 \qquad H(0)=0,
\end{equation}
where the supremum runs over pairwise disjoint pointed embedded open
disks $\Omega_i\subset X$, each containing $p_i$ and no other marked
point. Set
\begin{equation}\label{eq-radius-domain}
 K=\{y\in\R^I:a\cdot y<H(a)\text{ for every }0\ne a\geq0\}.
\end{equation}
Weights equal to zero are allowed in this definition.

\begin{maintheorem}[The exact radius domain]\label{thm-radius-domain}
For every stable marked $(X,P)$, every nonempty active set $I$, and
every choice of tangent frames, $H$ is finite and continuous on the
closed nonnegative cone. The set $K$ is nonempty, open, convex, and
closed under decreasing any coordinate. The map
\[
 F:(0,\infty)^I\longrightarrow K
\]
is a real-analytic diffeomorphism. Its Jacobian is symmetric positive
definite, so $F=\grad\Phi$ for a strictly convex real-analytic potential
$\Phi$, unique up to a constant. Moreover,
\begin{equation}\label{eq-radius-defect-main}
              0<H(x)-x\cdot F(x)\leq\kappa.
\end{equation}
The domain $K$ is also exactly the set of logarithmic radius vectors
of systems of pairwise disjoint closed analytic disks avoiding the
other marked points. Thus each such vector has a unique canonical
cap system with those radii, although the original disks need not
be canonical.
\end{maintheorem}

This is a statement about all radii together. Positive definiteness
implies that a cap's radius increases with its own squared length
when the other lengths are fixed. It does not assert a sign for
every mixed derivative, or identify two disk domains having one
common radius.

For the next theorem, a \emph{Jenkins--Strebel disk system with weights
$a$} means the characteristic disk domains of the unique Jenkins--Strebel
quadratic differential $Q_a$ whose characteristic domains are exactly
punctured disks at the positive-weight marks, whose double-pole
coefficient there is $-a_i$, and whose other marked poles are at most
simple. Its closed horizontal trajectories have circumference
$2\pi\sqrt{a_i}$. The complement of these disks is the critical graph,
with any zero-weight marked points on that graph. We justify existence,
uniqueness, and the exceptional three-puncture case in
Section~\ref{sec-radius-strebel}.

\begin{maintheorem}[Every large-length limit]\label{thm-radius-limit}
Let $x^{(m)}\in(0,\infty)^I$ satisfy
\[
 T_m=\sum_i x_i^{(m)}\longrightarrow\infty,
 \qquad x^{(m)}/T_m\longrightarrow a\geq0,
 \qquad \sum_i a_i=1.
\]
For $J=\{i:a_i>0\}$, the domains $D_i(x^{(m)})$, $i\in J$,
converge in pointed conformal-kernel sense to the Jenkins--Strebel
disks of $Q_a$, and their radii converge to the corresponding positive
radii $R_i(a)$. For $i\notin J$, $r_i(x^{(m)})\to0$, and every
normalized disk-map limit is the constant map $p_i$. Also
\[
 H(a)=\sum_{i\in J}a_i\log R_i(a),\qquad
 \lim_{t\to\infty}\frac{\Phi(x_0+ta)-\Phi(x_0)}t=H(a)
\]
for every $x_0>0$ and every $a\geq0$.
\end{maintheorem}

Conformal-kernel convergence concerns the domains seen from their
marked centers. No Hausdorff convergence of their boundaries is asserted.
If normalized lengths tend to $p$, the weights in this theorem are
proportional to $p_i^2$, rather than to $p_i$.

Here is the graph form of the result. Let $\Gamma$ be a connected
labelled graph with vertices $v$, internal edges $E$, and a set $L$
of active external legs. At $v$ fix a compact marked Riemann surface
$X_v$ with one marked point for every incident flag and any additional
cuspidal marks, and assume $\kappa_v=2g_v-2+n_v>0$.
Put $A=E\sqcup L\ne\varnothing$. A variable $x_e$ occurs at both
flags of edge $e$, including the two distinct flags of a loop; a
variable $x_l$ occurs once at its external leg. Write $B_vx$ for the
resulting vector of active squared lengths at $v$ and put
\begin{equation}\label{eq-radius-graph-data}
 \begin{split}
 H_\Gamma(a)&=\sum_v H_v(B_va),\qquad
 G(x)=\sum_v B_v^{\mathsf T}F_v(B_vx),\\
 K_\Gamma&=\{y\in\R^A:a\cdot y<H_\Gamma(a)
                         \text{ for every }0\ne a\geq0\}.
 \end{split}
\end{equation}
Vertices without active flags contribute zero to these sums.
The $e$th component of $G$ is $\log r_h+\log r_{h'}$ for its two
flags; the $l$th component is the external $\log r_l$.
Normalize the cap coordinates $w_h,w_{h'}$ by their tangent frames.
The toric twist $c_e\in S^1$ glues their boundary circles by
$w_hw_{h'}=c_e$ and determines the nonzero tangent tensor
\begin{equation}\label{eq-radius-tensor}
                     q_e=c_e r_hr_{h'}.
\end{equation}
The displayed scalar represents a tensor in
$T_{p_h}X_v\otimes T_{p_{h'}}X_{v'}$ in the chosen frames.

\begin{maintheorem}[The exact geodesic-gluing image]\label{thm-radius-graph}
In this setting, $G:(0,\infty)^A\to K_\Gamma$ is a real-analytic
diffeomorphism with symmetric positive definite Jacobian. Equal-length
geodesic gluing, with toric twists, has precisely the image
\[
 \bigl\{(q_e,r_l):
       ((\log|q_e|)_{e\in E},(\log r_l)_{l\in L})\in K_\Gamma\bigr\},
\]
and every choice of edge phases occurs exactly once for each length
vector. This image is a proper open subset of the full nonzero
tensor and positive-radius fiber. Its inclusion in that fiber is
a homotopy equivalence, naturally under changes of tangent frames
and finite automorphisms of the labelled construction. The same
conclusions hold fiberwise as the marked normalizations vary.
The surgery map is proper to its image, but is not proper to the
unrestricted target fiber. For a fixed labelled fiber, both spaces
have fundamental group $\mathbb Z^E$.
\end{maintheorem}

A fully marked real Fenchel--Nielsen twist records more than $c_e$:
one must either divide by integral twists on both sides, as here,
or lift the phase circle on both sides. After a finite quotient, the
equivariant homotopy equivalence still gives the appropriate induced
isomorphism of fundamental groups; the group of the quotient is not
asserted to be $\mathbb Z^E$.

\subsection*{Known results and what is proved here}

Mondello proves the existence, uniqueness, and finite-stratum
analyticity of inverse infinite grafting
\cite[Theorem~5.4 and Section~5.5, pp.~660--664]{Mondello}.
His proof at fixed boundary lengths already uses seam variations and
a nonnegative Green-identity energy. Here the lengths vary at fixed
punctured conformal structure, and the polarized identity concerns
the cap-radius Jacobian. Mondello's parametrization theorem does not
identify the image of the cap-radius vector or of graph gluing.
The energy identity and the uniform support-defect bound below give
those images.

Variational formulas relating a classical Liouville action to mapping
radii occur in Hadasz and Jask\'olski's work
\cite[Section~3, equations~(22)--(24)]{HadaszJaskolski}
and in F\i rat's hyperbolic string-vertex analysis
\cite[Appendix~B, equation~(B.1), p.~49]{Firat2023}.
In the latter normalization the derivative with respect to
$\lambda_i$ is $2\lambda_i\log r_i$; after $x_i=\lambda_i^2$
this is the same gradient relation. Thus the action interpretation
of this one-form is known. The argument here establishes strict
positivity by a direct polarized energy identity in arbitrary genus,
with fixed cusps, and uses it to prove the global image theorem.
Costello and Zwiebach use infinite grafting and hyperbolic collars
to construct string vertices
\cite[Section~3]{CostelloZwiebach}; the radius domain here is for
every positive length vector, without a small-length vertex bound.

The limiting extremal disks are classical Jenkins--Strebel objects.
We use Liu's precise extremal theorem, its equality statement, and
its reduced-modulus normalization
\cite[Theorem~3.4, p.~226; Lemma~1.7, pp.~218--219;
Lemma~1.2, p.~215]{Liu}. Their existence and extremal property are
classical. The elementary three-puncture descent in
Section~\ref{sec-radius-strebel} covers the stable type excluded by
the complexity assumption in Liu's statement.

Large-boundary convergence to Jenkins--Strebel geometry is also known.
For a fixed punctured conformal surface and positive finite boundary
lengths, Mondello identifies the limiting projective multi-arc and
proves convergence of normalized collapsing-map Hopf differentials
and Schwarzians, allowing zero limiting perimeter weights
\cite[Theorem~5.12, pp.~666--667]{Mondello}.
F\i rat analyzes the genus-zero limit with fixed positive length ratios
and its local coordinates by a WKB calculation
\cite[Section~2.2, pp.~11--14]{Firat2023}; Costello and Zwiebach
also describe the common-length ribbon-graph and Strebel limit
\cite[Section~6, item~3, p.~22]{CostelloZwiebach}.
Theorem~\ref{thm-radius-limit} gives a direct support-defect proof
of pointed conformal-kernel and radius convergence for the full
canonical caps, with fixed inactive cusps allowed, and of constant
normalized disk-map limits at zero-weight marks. The squared weights
express the usual relation between Strebel circumferences and
double-pole coefficients.

Grothendieck's proposed symmetric orange picture is an asymptotic
picture, not the general finite-length cap configuration. Michel
Hua has raised an extremal-length objection to the latter
interpretation.
Section~\ref{sec-radius-examples} proves an explicit form of that
obstruction and separates it from the symmetric limiting calculation.

\section{Proof overview}\label{sec-radius-overview}

The local difficulty is that the hyperbolic core and its flat caps
move while the underlying punctured conformal surface stays fixed.
The grafted metric has matching first derivatives at a seam. Its
variation therefore satisfies a curvature equation on the core,
a harmonic equation on the cap, and an explicitly computable jump
of the normal derivative. A second harmonic function measures the
motion of the cap coordinate. Adding their Green identities removes
the seam term and expresses the radius Jacobian as a sum of positive
energies. Stability is used in the positive-area core term.

Local positivity does not by itself determine the range. The cyclic
cover of a puncture gives a uniform upper bound for every admissible
disk radius. Hyperbolic collars force a radius to vanish uniformly
when its own length tends to zero. In the other direction, comparing
the area of a truncated grafted metric with disjoint competing
annuli bounds the support defect by the Euler characteristic,
independently of the lengths. These facts exclude every escape
direction over a compact subset of $K$. Properness and local
invertibility then prove the exact image.

The same area bound makes a large-length cap system asymptotically
extremal for its limiting weights. Normal families and the equality
case of the Jenkins--Strebel extremal theorem identify the limit.
A disk with zero limiting weight must collapse, because the
positive-weight characteristic disks already have complement with
empty interior. Finally, a graph repeats length variables at its
flags. Pulling back and adding the component potentials preserves
strict convexity; the same escape argument proves the graph theorem.

\section{Regularity and the energy identity}\label{sec-radius-energy}

This section proves the local analytic and positivity statements
needed to treat radii as coordinates. We use the Laplacian
$\Delta=\operatorname{div}\grad$, so Green's formula has a negative
Dirichlet-energy term when the Laplacian is moved to the other factor.
Let $M_x$ be the hyperbolic core, including inactive cusp ends, and
let $g_x$ be its metric extended flatly over the active cylinders.
If $w_i:D_i(x)\to\D$ is the normalized cap coordinate, then
\begin{equation}\label{eq-radius-flat}
                   g_x=x_i\left|\frac{dw_i}{w_i}\right|^2
                  \quad\hbox{on }D_i(x)\setminus\{p_i\}.
\end{equation}

\begin{lemma}[Analytic variation and seam regularity]\label{lem-radius-regularity}
On each fixed active stratum, the cap coordinates, their radii, and
their analytic boundary curves vary real analytically with $x$,
locally in the parameter and on compact subsets of the corresponding
coordinate neighborhoods. The metric $g_x$ is $C^{1,1}$ across each
seam and smooth on each side. Its first parameter variations have
continuous traces there and smooth one-sided normal derivatives.
The same assertions apply with any fixed set of inactive cusps.
\end{lemma}

\begin{proof}
The idea is to move Mondello's analytic family of hyperbolic cores
onto one fixed punctured surface by identifications that are
conformal near the seams and the punctures, so that analytic
dependence follows from the parameter-dependent Beltrami theorem
\cite[Theorem~A]{ElEmamSagman}. The analytic
part of Mondello's theorem cited in Section~1 supplies an analytic
family of marked hyperbolic cores on a finite positive-length
stratum. In a conformal collar, write $\zeta=u+iy$, with $u$ of
period $2\pi\lambda_i$. The seam is $y=0$, the core has $y<0$, and
the continued metric is
\begin{equation}\label{eq-radius-seam-model}
 g_x=\begin{cases}\sec^2y\,|d\zeta|^2,&y\leq0,\\
                         |d\zeta|^2,&y\geq0.
       \end{cases}
 \qquad w_i=\exp\bigl((-y+iu)/\lambda_i\bigr).
\end{equation}
The two log densities and their first derivatives agree at zero;
their second derivatives are bounded on either side. This proves
the stated $C^{1,1}$ regularity.

For a nearby length $\lambda_i'=b\lambda_i$, identify its collar
and cylinder by $u'=bu$, $y'=by$. Both pulled-back metrics are
conformal to $|d\zeta|^2$: their densities are respectively
$b^2\sec^2(by)$ and $b^2$. In particular, the pulled-back complex
structure is unchanged near the seam and throughout the attached
cap; the cap coordinate in \eqref{eq-radius-seam-model} is unchanged
by this identification. Extend them over the core by multiplying
their analytic coordinate displacements by fixed smooth cutoffs
supported in larger collar charts, and use the identity outside
those charts. At inactive cusps
use standard cusp coordinates and conformal identifications near
the punctures. The resulting complex structures form a spatially
smooth, real-analytic parameter family on one fixed differentiable
punctured surface, with Beltrami coefficient zero near the seams
and the punctures. The uniform bound on the coefficient is strictly
less than one after restricting to a small parameter neighborhood.

The parameter-dependent Beltrami theorem, in the spatially smooth
form of El Emam and Sagman
\cite[Theorem~A]{ElEmamSagman}, now makes normalized uniformizing
maps analytic in the parameter in every finite local Sobolev norm.
Sobolev embedding gives the needed smooth local dependence. Its
holomorphic parameter statement applies to a local complexification
of this real-analytic family. More explicitly, lift the coefficient
to the disk universal cover of the reference punctured surface
and reflect it across the unit circle to the sphere. Reflection
gives a real-analytic family in $L^\infty$, which is locally
complexified for that theorem; reflection itself need not be
holomorphic in a complex parameter. The normalized
solution preserves that circle. Invariance of the lifted coefficient
under the reference deck group makes the conjugated deck maps
holomorphic automorphisms of the disk. Their coefficients vary
analytically: for three fixed distinct interior points $z_j$, the
map conjugate to $\gamma$ is determined by the correspondences
$f_x(z_j)\mapsto f_x(\gamma z_j)$, all analytic in the parameter.
Since the marked conformal class is fixed, the
uniformizing groups are conjugate. A conjugacy is analytic after
normalizing three distinct attracting fixed points of hyperbolic
deck elements: each such fixed point is a simple root of the
corresponding M\"obius fixed-point equation. The normalized
uniformizations therefore descend to analytic conformal
identifications with the fixed $(X,P)$. Stability makes a conformal
automorphism isotopic to the identity trivial, so these
identifications have no residual marking ambiguity.

Near a seam or marked point the Beltrami coefficient is zero.
The identifications there are holomorphic, and their complex
derivatives depend analytically by Cauchy's formula. Normalize the
nonzero derivative of each cap coordinate to be positive in its
tangent frame. Its modulus and the necessary phase are real
analytic locally. This proves the assertions about cap coordinates,
radii, and boundaries. Differentiating the matching first jets in
\eqref{eq-radius-seam-model} proves continuity of the first metric
variation and the existence of its one-sided derivatives. No common
second derivative across the seam is asserted.
\end{proof}

Fix $x$ and a tangent vector $a\in\R^I$. In a fixed conformal
coordinate write $g_x=e^{2u_x}|dz|^2$ and set $h_a=\delta_a u_x$.
The difference of two log densities under a parameter variation
is scalar, so this defines a function on $X\setminus P$.
On cap $i$ put
\begin{equation}\label{eq-radius-variation-functions}
 c_{i,a}=\frac{a_i}{2x_i},\qquad
 V_{i,a}=\lambda_i\operatorname{Re}(\delta_a\log w_i),\qquad
 y=-\lambda_i\log|w_i|.
\end{equation}
The derivative of $\log w_i$ is single valued and holomorphic
through $p_i$, because every varied $w_i$ has the same simple zero.
Thus $V_{i,a}$ is harmonic on the filled cap. Differentiating
\eqref{eq-radius-flat} gives
\begin{equation}\label{eq-radius-cap-variation}
 h_a=c_{i,a}-\partial_y V_{i,a},\qquad
 V_{i,a}(p_i)=-\lambda_i(DF(x)a)_i.
\end{equation}
The moving seam is $\log|w_i|=0$, so its displacement into the cap
has normal velocity $V_{i,a}$. With $ds=\lambda_i\,d\theta$ on the
seam $\Gamma_i$, the mean-value identity gives
\begin{equation}\label{eq-radius-seam-mean}
 \int_{\Gamma_i}V_{i,a}\,ds=-2\pi x_i(DF(x)a)_i.
\end{equation}

\begin{lemma}[The transmission equations]\label{lem-radius-transmission}
The first variation satisfies
\[
 (\Delta_{g_x}-2)h_a=0\quad\hbox{on }M_x,
 \qquad \Delta_{g_x}h_a=0\quad\hbox{on every flat cap}.
\]
Using the same unit normal $\partial_y$, directed from core to cap,
on both sides of a seam, its normal derivatives satisfy
\begin{equation}\label{eq-radius-jump}
       \partial_yh_a|_{\mathrm{cap}}
       -\partial_yh_a|_{\mathrm{core}}=V_{i,a}.
\end{equation}
At active ends $h_a=c_{i,a}+O(e^{-y/\lambda_i})$ and
$V_{i,a}=V_{i,a}(p_i)+O(e^{-y/\lambda_i})$, with the same decay
for their nonconstant derivatives. At an inactive cusp, with
$Y=-\log|z|$, $h_a=O(Y^{-1})$ and its unit-normal derivative is
$O(Y^{-1})$. All Dirichlet integrals below are finite, as is
$\int_{M_x}h_a^2\,dA$; the end terms in their Green identities vanish.
\end{lemma}

\begin{proof}
The curvature equation is $\Delta_z u_x=e^{2u_x}$ on the core
and $\Delta_z u_x=0$ on a cap. Differentiation, justified by
Lemma~\ref{lem-radius-regularity}, proves the interior equations.
At $y=0$ the log density in \eqref{eq-radius-seam-model} has
second normal derivative $1$ on the core and $0$ on the cap.
Differentiate equality of its first derivatives at the moving
seam. The variation of the normal cancels because the complete
first jets coincide there. The displacement term is $V_{i,a}$,
which gives \eqref{eq-radius-jump}. This argument can equally be
made in a fixed Euclidean conformal chart: velocity acquires a
factor $e^u$ and a normal derivative acquires $e^{-u}$, which cancel.

The active-end estimates follow by expanding the holomorphic
function $\delta_a\log w_i$ at its center. Its nonconstant terms
are powers of $w_i$, whose modulus is $e^{-y/\lambda_i}$.
At an inactive cusp choose a uniformizing coordinate
$q_s(z)=b_sz+O(z^2)$ for the varied metric. Then
\[
 g_s=\frac{|dq_s|^2}{|q_s|^2(\log|q_s|)^2},\qquad b_s\ne0.
\]
Its logarithmic variation is $O(Y^{-1})+O(e^{-Y})$, with
$Y$-derivative $O(Y^{-2})+O(e^{-Y})$ and angular derivative
$O(e^{-Y})$. The cusp metric is comparable to
$(dY^2+d\theta^2)/Y^2$. These bounds give finite Dirichlet
energy and finite $L^2$ mass on the cusp. A truncating circle has
length $O(Y^{-1})$, and its polarized Green boundary term is
$O(Y^{-3})+o(1)$. On active cylinders exponential decay makes
the boundary terms vanish. These estimates prove all convergence
assertions, including those for two different tangent vectors.
\end{proof}

\begin{proposition}[The positive energy identity]\label{prop-radius-energy}
For $a,b\in\R^I$, define
\[
 \begin{split}
 \mathcal E(h_a,h_b)&=
   \int_{X\setminus P}\langle\nabla h_a,\nabla h_b\rangle_{g_x}\,dA
                   +2\int_{M_x}h_ah_b\,dA,\\
 \mathcal D(V_a,V_b)&=
   \sum_{i\in I}\int_{D_i(x)\setminus\{p_i\}}
        \langle\nabla V_{i,a},\nabla V_{i,b}\rangle_{g_x}\,dA.
 \end{split}
\]
Then
\begin{equation}\label{eq-radius-energy}
             \pi b^{\mathsf T}DF(x)a
               =\mathcal E(h_a,h_b)+\mathcal D(V_a,V_b).
\end{equation}
Consequently $DF(x)$ is symmetric positive definite.
\end{proposition}

\begin{proof}
Truncate all ends, integrate the transmission equations separately
on the core and caps, and then let the truncation tend to infinity.
Lemma~\ref{lem-radius-transmission} removes all end terms.
The outward normal of the core is $+\partial_y$, whereas the
outward normal of the cap at its seam is $-\partial_y$.
Equation~\eqref{eq-radius-jump} therefore gives
\[
             \mathcal E(h_a,h_b)
                   =-\sum_i\int_{\Gamma_i} V_{i,a}h_b\,ds.
\]
The function $V_{i,b}$ is harmonic, and by
\eqref{eq-radius-cap-variation} its outward normal derivative
at the seam is $h_b-c_{i,b}$. A second Green identity gives
\[
 \mathcal D(V_a,V_b)
  =\sum_i\int_{\Gamma_i}V_{i,a}(h_b-c_{i,b})\,ds
  =\sum_i\int_{\Gamma_i}V_{i,a}h_b\,ds
                      +\pi\sum_i b_i(DF(x)a)_i,
\]
where the last equality is \eqref{eq-radius-seam-mean}.
Adding proves \eqref{eq-radius-energy}.

The right-hand side is symmetric. With $b=a$ it is nonnegative.
If it is zero, the gradient of $h_a$ vanishes on every region,
and its square integral makes $h_a=0$ on the positive-area
hyperbolic core. Continuity at the seams gives $h_a=0$ on the caps.
Its limit there is $c_{i,a}$, so every $a_i=0$.
This proves strict positivity.
\end{proof}

\begin{corollary}[The potential and global injectivity]\label{cor-radius-potential}
There is a real-analytic strictly convex function $\Phi$ on
$(0,\infty)^I$, unique up to a constant, with $\grad\Phi=F$.
The map $F$ is injective and is a real-analytic local diffeomorphism.
\end{corollary}

\begin{proof}
Proposition~\ref{prop-radius-energy} makes the one-form
$\sum_i F_i\,dx_i$ closed. The positive orthant is convex, so its
path integral defines $\Phi$; its Hessian is $DF>0$.
For $x\ne x'$ the segment between them lies in that orthant and
\[
 (x'-x)\cdot(F(x')-F(x))
  =\int_0^1(x'-x)^{\mathsf T}
       DF(x+t(x'-x))(x'-x)\,dt>0.
\]
This proves injectivity. Analytic local inversion follows from
the nonzero determinant of $DF$ and
Lemma~\ref{lem-radius-regularity}.
\end{proof}

\section{Uniform bounds and the exact radius domain}\label{sec-radius-image}

This section controls both small and large lengths uniformly; these
controls turn local invertibility into the global conclusion.

\begin{lemma}[The peripheral-cover radius bound]\label{lem-radius-cover}
There are finite constants $C_i>0$, depending only on $(X,P)$ and
the tangent frames, such that every admissible pointed disk at
$p_i$ has radius at most $C_i$. Normalized maps of such disks form
a normal family in the peripheral cyclic cover. A sequence whose
radii are bounded below has a subsequence converging to an embedded
pointed disk, in pointed conformal-kernel sense. Limits of disjoint
disks have disjoint interiors.
\end{lemma}

\begin{proof}
Give $X\setminus P$ its complete finite-area hyperbolic metric.
The cyclic cover associated to a positively oriented peripheral
loop at $p_i$ is conformally $\D^*$, since the corresponding
deck transformation is parabolic. Its projection
$\pi_i:\D^*\to X\setminus P$ extends across zero to $p_i$ with
nonzero derivative: over a sufficiently small cusp neighborhood
the peripheral covering has degree one. Let $C_i$ be the modulus
of this derivative in the chosen frame.

If $f:\D\to X$ parametrizes an admissible pointed embedded disk,
its restriction to $\D^*$ lifts to this cyclic cover. The lift
$\widetilde f:\D\to\D$ extends across zero, fixes zero, and is
injective. Schwarz's lemma gives
\[
              R(f(\D))=C_i|\widetilde f'(0)|\leq C_i.
\]
The lifts are a bounded family of holomorphic maps. A positive
lower bound on the radii prevents a subsequential limit from
being constant. A nonconstant limit of univalent maps is
univalent. Its projection is also injective: if two distinct
preimages had the same projected value, choose disjoint small
neighborhoods on which the two projected maps are biholomorphic.
Uniform convergence and the argument principle would make their
approximating images overlap, contrary to injectivity. The same
argument applied to two different disks proves disjointness of
the limiting interiors. The limit cannot acquire another marked
point, since the covering projection omits those points.

For clarity, this convergence gives the full kernel assertion.
Every compact subset of the limiting image is covered by finitely
many inverse-function neighborhoods and is eventually in the
approximating images. Conversely, suppose a larger connected open
neighborhood of the center had this eventual-compact-containment
property. On it the inverse maps to $\D$ have a normal subsequence,
whose limit agrees with the inverse of $f$ on its image. That
limit is nonconstant, hence takes its values in $\D$ by the maximum
principle. The identity $f\circ f^{-1}=\mathrm{id}$ then extends
to the whole larger neighborhood. It was therefore contained in
the limiting image. This is precisely pointed conformal-kernel
convergence.
\end{proof}

\begin{lemma}[Support continuity on zero-weight faces]\label{lem-radius-support-continuity}
The function $H$ in \eqref{eq-radius-support} is finite, convex,
positively homogeneous, and continuous on $[0,\infty)^I$.
The set $K$ in \eqref{eq-radius-domain} is open, convex, and
closed under coordinatewise decrease.
\end{lemma}

\begin{proof}
Put $U_i=\log C_i$, using Lemma~\ref{lem-radius-cover}.
A fixed system of small disjoint disks gives a finite lower
bound for $H(a)$, and $a\cdot U$ is an upper bound. Convexity
and homogeneity follow from its definition as a supremum of
linear functions. To prove continuity at boundary weights, use
the nonnegative cost function
\[
 \mathcal J(a)=a\cdot U-H(a)
    =\inf_{(\Omega_i)}\sum_i a_i\bigl(U_i-\log R(\Omega_i)\bigr).
\]
If $a^{(m)}\to a\geq0$, then for each $\varepsilon>0$ and all
large $m$, $a_i^{(m)}\geq(1-\varepsilon)a_i$ whenever $a_i>0$.
The other summands remain nonnegative. Thus
$\mathcal J(a^{(m)})\geq(1-\varepsilon)\mathcal J(a)$.
For the reverse bound, choose one disk system whose cost at $a$
is within $\varepsilon$ of $\mathcal J(a)$. Its cost varies continuously
with the weights, giving
$\limsup_m \mathcal J(a^{(m)})\leq \mathcal J(a)+\varepsilon$.
This argument includes $a=0$, and proves continuity of $\mathcal J$ and $H$.

For any $y\in K$, the continuous function $H(a)-a\cdot y$ has
a positive minimum on the compact simplex $a\geq0$, $\sum_i a_i=1$.
The inequalities still hold after a sufficiently small perturbation
of $y$, proving openness. Convexity follows by taking convex
combinations in each strict inequality. Nonnegative weights make
each inequality persist under coordinatewise decrease.
\end{proof}

\begin{lemma}[Collar enlargement and uniform collapse]\label{lem-radius-collar}
For every finite $x>0$, the canonical caps can be enlarged
simultaneously to disjoint admissible disks with all radii strictly
larger. More quantitatively,
\begin{equation}\label{eq-radius-collar-bound}
 F_i(x)\leq U_i-
   \frac{\arctan(\operatorname{csch}(\pi\sqrt{x_i}))}{\sqrt{x_i}}.
\end{equation}
Consequently $F(x)\in K$, and $F_i(x)\to-\infty$ as $x_i\to0$,
uniformly in all other coordinates.
\end{lemma}

\begin{proof}
The collar theorem gives pairwise disjoint inward half-collars
of width
\[
       w(\ell)=\operatorname{arcsinh}\bigl(1/\sinh(\ell/2)\bigr)
\]
at the boundary geodesics. Apply the usual two-sided theorem to
the double of the core and restrict to one half; cusps cause no
change. We use the normalization in
\cite[Theorem~2.18, pp.~22--24]{McMullen}.
In normal distance $t$ and arclength $u$ the collar metric is
$dt^2+\cosh^2t\,du^2$. Its conformal height in the $y$ coordinate
of \eqref{eq-radius-seam-model} is
\[
        \int_0^{w(\ell)}\frac{dt}{\cosh t}
                  =\arctan(\sinh w(\ell)).
\]
Adjoining this collar to the flat cap multiplies its conformal
radius by the exponential of this height divided by $\lambda_i$.
If necessary use widths just below $w(\ell_i)$ and take a limit.
The enlarged disks are disjoint and avoid all other marks.
Lemma~\ref{lem-radius-cover} bounds their radii by $C_i$ and gives
\eqref{eq-radius-collar-bound} after $\ell_i=2\pi\sqrt{x_i}$.

Every nonzero nonnegative weight sees a strict increase of the
weighted logarithmic radius, so $a\cdot F(x)<H(a)$.
As $x_i\to0$, the arctangent in the numerator tends to $\pi/2$.
The bound is independent of every other coordinate, proving the
uniform collapse assertion.
\end{proof}

\begin{proposition}[The uniform area defect]\label{prop-radius-defect}
For all $x>0$,
\[
                        0<H(x)-x\cdot F(x)\leq\kappa.
\]
\end{proposition}

\begin{proof}
The hyperbolic core has area $2\pi\kappa$ by Gauss--Bonnet.
In the grafted metric every loop in the peripheral free homotopy
class of $p_i$ has length at least $\ell_i$. Indeed, collapse each
flat cylinder to its seam. This is length nonincreasing and
retracts to the core. In the hyperbolic core the boundary geodesic
is shortest in its class, as follows by lifting to its hyperbolic
axis in the double.

For any annulus of conformal modulus $m$, use a conformal cylinder
$(\R/\mathbb Z)\times(0,m)$ with metric
$\rho^2(d\theta^2+ds^2)$. If each horizontal loop has length at
least $\ell$, Cauchy--Schwarz gives
\begin{equation}\label{eq-radius-annulus-area}
 \area\geq\int_0^m\left(\int_0^1\rho\,d\theta\right)^2ds
                    \geq\ell^2m.
\end{equation}
This holds for the piecewise smooth grafted metric as well.

Fix any competing disjoint disk system $(\Omega_i)$. For small
$\varepsilon>0$, remove $|z_i|<\varepsilon$ at every active mark,
choosing these disks inside both $\Omega_i$ and $D_i(x)$.
The competitor annuli are disjoint and lie in the truncated
grafted surface; a competitor cannot meet a removed disk belonging
to another competitor. If $R_i=R(\Omega_i)$, the modulus of its
annulus is
\[
          m_i(\varepsilon)
              =\frac1{2\pi}\log\frac{R_i}{\varepsilon}+o(1).
\]
To see this without a boundary regularity assumption, apply its
normalized Riemann map. The inner curve lies between circles
of radii $(\varepsilon/R_i)(1+o(1))$, giving the formula by
monotonicity of annulus modulus.

Integration of \eqref{eq-radius-flat} gives the total truncated
area
\[
        2\pi\kappa+2\pi\sum_i x_i\log\frac{r_i(x)}\varepsilon
                             +o(1).
\]
Inactive cusps have finite area already included in the core.
Apply \eqref{eq-radius-annulus-area} to all competitor annuli,
use $\ell_i^2=4\pi^2x_i$, and cancel the common logarithmic
divergences. The result is
\[
          \sum_i x_i\log R_i\leq x\cdot F(x)+\kappa.
\]
Take the supremum over all competing disks. Strict positivity
is Lemma~\ref{lem-radius-collar}, applied to the nonzero weight $x$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm-radius-domain}]
The properties of $H$ and $K$ follow from
Lemmas~\ref{lem-radius-support-continuity} and
\ref{lem-radius-collar}; in particular $K$ contains $F(x)$ and
is nonempty. Corollary~\ref{cor-radius-potential} gives the
potential, injectivity, and local analytic inversion.

We prove that $F$ is proper as a map into $K$. Suppose $F(x^{(m)})$
lies in a compact subset of $K$. Lemma~\ref{lem-radius-collar}
bounds every coordinate $x_i^{(m)}$ away from zero. If
$T_m=\sum_i x_i^{(m)}$ were unbounded, pass to a subsequence with
$T_m\to\infty$, $x^{(m)}/T_m\to a\geq0$, $\sum_i a_i=1$,
and $F(x^{(m)})\to y\in K$. Proposition~\ref{prop-radius-defect}
and homogeneity give
\[
 0<H(x^{(m)}/T_m)-(x^{(m)}/T_m)\cdot F(x^{(m)})
                         \leq\kappa/T_m.
\]
Continuity of $H$ implies $H(a)=a\cdot y$, contrary to $y\in K$.
Thus the preimages lie in a compact subset of the positive orthant.
The image of $F$ is open by local inversion and closed in $K$ by
properness. The nonempty convex set $K$ is connected, so the image
is all of $K$. The analytic local inverses agree by injectivity.
The quantitative bound is Proposition~\ref{prop-radius-defect}.

Finally, any system of disjoint closed analytic disks avoiding the
other marks can be enlarged slightly, still disjointly. Every
nonzero nonnegative weighted radius sum increases, so its original
logarithmic radius vector lies in $K$. Conversely, the closures of
canonical caps have disjoint analytic boundary circles and avoid
the other marks. Surjectivity gives such a system for every vector
in $K$, and injectivity gives its unique canonical representative.
\end{proof}

\begin{corollary}[Recession of the potential]\label{cor-radius-recession}
For $x_0>0$ and $a\geq0$,
\[
 \lim_{t\to\infty}a\cdot F(x_0+ta)=H(a),\qquad
 \lim_{t\to\infty}\frac{\Phi(x_0+ta)-\Phi(x_0)}t=H(a).
\]
\end{corollary}

\begin{proof}
The assertion is immediate for $a=0$. Otherwise the support
inequality gives $a\cdot F(x_0+ta)<H(a)$. The defect estimate
and $F_i\leq U_i$ give the lower bound
\[
 a\cdot F(x_0+ta)
       \geq\frac{H(x_0+ta)-\kappa-x_0\cdot U}{t}.
\]
By homogeneity and continuity the right side tends to $H(a)$.
Integrating $d\Phi(x_0+ta)/dt=a\cdot F(x_0+ta)$ and taking
Ces\`aro means proves the second limit.
\end{proof}

\section{The weighted Jenkins--Strebel boundary}\label{sec-radius-strebel}

This section identifies the extremal disks in the support function
and proves all the convergence assertions, including zero weights.

\begin{proposition}[The classical weighted extremum]\label{prop-radius-strebel-extremum}
For every $0\ne a\geq0$, there is a unique Jenkins--Strebel
differential $Q_a$ whose characteristic domains are exactly punctured
disks at the positive-weight marks, with double-pole coefficient
$-a_i$ there and at most simple poles at the other marks.
Its characteristic disk domains $D_i(a)$, $a_i>0$, have complement
with empty interior. Among disjoint pointed disks at those marks,
avoiding all the remaining marks, they uniquely maximize
$\sum_{a_i>0}a_i\log R_i$. Their maximum equals $H(a)$.
\end{proposition}

\begin{proof}
When $3g+n-3>0$, the existence and uniqueness are
\cite[Theorem~3.4, p.~226]{Liu}, with only the positive-weight
marks distinguished and all characteristic domains required to be
their punctured disks.
The decomposition consists of their characteristic punctured
disks and the critical graph. The weighted maximality and strict
equality characterization are
\cite[Lemma~1.7, pp.~218--219]{Liu}. The reduced modulus of a
pointed disk is $(2\pi)^{-1}\log R$ in the chosen local frame
\cite[Lemma~1.2, p.~215]{Liu}; the squared circumferences
$4\pi^2a_i$ therefore give exactly this weighted-logarithm
functional up to one common positive factor.

The stable type not covered by that complexity assumption is
$(g,n)=(0,3)$. Put the marks at $0,1,\infty$ and use the double
cover $z=w^2$, with four marked preimages $0,1,-1,\infty$.
For downstairs weights $(a_0,a_1,a_\infty)$, assign upstairs
weights $(4a_0,a_1,a_1,4a_\infty)$. The four-puncture theorem
applies. Its unique differential is invariant under $w\mapsto-w$,
so descends to a quadratic differential in $z$. At an unselected
branch mark, invariance rules out a simple-pole term upstairs;
an invariant holomorphic term descends with at most a simple pole.
At a selected branch mark the double-pole coefficient divides
by four, and the circumference divides by two. Over $1$ the two
characteristic disks are exchanged. At a branch mark an invariant
pointed disk is quotiented by its order-two rotation, again giving
a disk. Thus the descended domains have exactly the required
poles and circumferences, and their complement is the descended
critical graph. Pulling back any second candidate proves uniqueness.

Extremality and its equality case descend as well. At a branch
mark the radii satisfy $R_{\mathrm{up}}^2=R_{\mathrm{down}}$;
at either preimage of $1$, $R_{\mathrm{up}}=R_{\mathrm{down}}/2$.
Hence a pulled-back disk system has weighted sum
\[
 2\bigl(a_0\log R_0+a_1\log R_1+a_\infty\log R_\infty\bigr)
                              -2a_1\log2.
\]
The last term is independent of the competitor. Upstairs
maximality and strict equality give both downstairs assertions.
Other tangent frames change only fixed additive constants.

Finally, the supremum defining $H(a)$ also asks for disks at the
zero-weight active marks. This does not change its value.
Shrink each positive-weight characteristic disk in its unit-disk
coordinate. Its closure then avoids all the other marks and the
other shrunken closures. Small disks can be inserted at every
zero-weight active mark. Letting the shrink factor tend to one
recovers the asserted maximum for the positive-weight functional.
The reverse inequality follows from its extremal property.
\end{proof}

The restriction on characteristic domains is necessary for uniqueness.
On the fixed four-punctured sphere
$\PP^1\setminus\{0,1,2,\infty\}$, let
$\gamma=\{|z-\tfrac12|=\tfrac34\}$, which separates the first two
punctures from the other two. It is an admissible nonperipheral
curve. For each $h>0$, Liu's height theorem
\cite[Theorem~3.1, p.~223]{Liu} gives a Jenkins--Strebel differential
$Q_h$ with one characteristic annulus of type $\gamma$ and height
$h$, and with circumference $2\pi$ at each of the four punctures.
Every $Q_h$ has double-pole coefficient $-1$ at every puncture.
The differentials $Q_1$ and $Q_2$ are distinct, since the height of
their characteristic annulus is determined by the differential.
They have the same pole data; their open annulus lies outside their
characteristic punctured disks. The uniqueness in
Proposition~\ref{prop-radius-strebel-extremum} therefore specifies
all the characteristic domains, as required in the definition
before Theorem~\ref{thm-radius-limit}.

\begin{proof}[Proof of Theorem~\ref{thm-radius-limit}]
Keep $U_i=\log C_i$ and $\mathcal J(a)=a\cdot U-H(a)$ from
Lemma~\ref{lem-radius-support-continuity}. Put
$a^{(m)}=x^{(m)}/T_m$ and
$b_i^{(m)}=U_i-F_i(x^{(m)})\geq0$.
Proposition~\ref{prop-radius-defect} gives
\begin{equation}\label{eq-radius-asymptotic-cost}
 0<\sum_i a_i^{(m)}b_i^{(m)}-\mathcal J(a^{(m)})\leq\kappa/T_m.
\end{equation}
Continuity of $\mathcal J$ bounds this total nonnegative cost. For
$i\in J=\{i:a_i>0\}$, the coefficient $a_i^{(m)}$ is bounded
below, so $b_i^{(m)}$ is bounded above. Thus their radii have
positive lower bounds. Lemma~\ref{lem-radius-cover} gives a
subsequence converging to disjoint embedded pointed disks
$D_i^*$, with radii $R_i^*>0$ and with no other marks inside.

Drop the nonnegative terms outside $J$ in
\eqref{eq-radius-asymptotic-cost}, and pass to the limit:
\[
       \sum_{i\in J}a_i(U_i-\log R_i^*)\leq \mathcal J(a),
       \qquad \sum_{i\in J}a_i\log R_i^*\geq H(a).
\]
Shrinking these disks and inserting small disks at the remaining
active marks, as in Proposition~\ref{prop-radius-strebel-extremum},
gives the reverse inequality. Equality and that proposition's
uniqueness identify the disks as $D_i(a)$. Every convergent
subsequence has the same limit; normality then gives convergence
of the whole sequence at each positive-weight mark.

Suppose a zero-weight radius did not tend to zero. Along a
subsequence it would have a positive lower bound, and
Lemma~\ref{lem-radius-cover} would give an additional nonempty
open limiting disk. Its interior would be disjoint from every
$D_i(a)$, $i\in J$. This is impossible because their complement
is the critical graph and has empty interior. Therefore every
zero-weight radius tends to zero. A nonconstant subsequential
limit of the normalized lifted maps would be univalent with
nonzero derivative at the center, contradicting that radius
limit. All limits are consequently the constant center maps.

The formula for $H(a)$ is
Proposition~\ref{prop-radius-strebel-extremum}, and the potential
limit is Corollary~\ref{cor-radius-recession}. This proves every
assertion of the theorem.
\end{proof}

\section{Geodesic gluing along a stable graph}\label{sec-radius-graph}

This section proves that the component radius theorem survives the
equal-length constraints imposed by a graph. Keep the notation
of \eqref{eq-radius-graph-data}. On each vertex with active flags,
choose a potential from Corollary~\ref{cor-radius-potential} and set
\[
                        \Psi_\Gamma(x)=\sum_v\Phi_v(B_vx).
\]
The combined incidence map $B=(B_v)_v$ is injective: each variable
occurs at at least one flag, and different variables have different
flag coordinates. This includes loops and external legs.

\begin{proof}[Proof of Theorem~\ref{thm-radius-graph}]
As outlined in Section~\ref{sec-radius-overview}, we add the pulled-back
component potentials and repeat the escape argument of
Theorem~\ref{thm-radius-domain}. The chain rule gives $\grad\Psi_\Gamma=G$ and
\begin{equation}\label{eq-radius-graph-hessian}
               DG(x)=\sum_v B_v^{\mathsf T}DF_v(B_vx)B_v.
\end{equation}
For a nonzero vector $z$, at least one $B_vz$ is nonzero.
Theorem~\ref{thm-radius-domain} therefore makes
$z^{\mathsf T}DG(x)z>0$. Thus $G$ is locally analytically
invertible and globally injective by the same segment integral
as in Corollary~\ref{cor-radius-potential}.

The function $H_\Gamma$ is continuous and homogeneous on the
closed nonnegative cone. Its strict support domain is open and
convex by the compact-simplex argument of
Lemma~\ref{lem-radius-support-continuity}. For $0\ne a\geq0$,
some $B_va\ne0$; applying the strict component inequalities gives
\[
 a\cdot G(x)=\sum_v(B_va)\cdot F_v(B_vx)
                         <\sum_vH_v(B_va)=H_\Gamma(a).
\]
In particular $K_\Gamma$ is nonempty. Summing
Proposition~\ref{prop-radius-defect} yields
\begin{equation}\label{eq-radius-graph-defect}
       0<H_\Gamma(x)-x\cdot G(x)\leq\sum_v\kappa_v.
\end{equation}

If $G(x^{(m)})$ stays in a compact subset of $K_\Gamma$, no
coordinate $x_j^{(m)}$ can approach zero. At a leg its output
would tend uniformly to $-\infty$ by
Lemma~\ref{lem-radius-collar}. At an edge its two flag terms
both tend to $-\infty$; the uniform upper bounds also suffice
to exclude cancellation. If $T_m=\sum_jx_j^{(m)}$ were unbounded,
normalize by $T_m$ and take a subsequence as in the proof of
Theorem~\ref{thm-radius-domain}. Equation~\eqref{eq-radius-graph-defect}
would give a support equality at a point of $K_\Gamma$, which is
impossible. Hence $G$ is proper into $K_\Gamma$. Its nonempty
image is open and closed there, and therefore equals $K_\Gamma$.

On each seam, the normalized cap coordinate has arclength
element $\lambda_h|d\arg w_h|$. Equal lengths at the two flags
of an edge make $w_hw_{h'}=c_e$ an orientation-reversing circle
isometry for every $c_e\in S^1$. Its tangent tensor is exactly
\eqref{eq-radius-tensor}, since the derivative of the inverse
cap map has modulus $r_h$. Conversely, its modulus gives $G_e(x)$
and its phase gives $c_e$. The analytic inverse of $G$ therefore
proves the asserted bijection and analyticity for all tensor
and external-radius coordinates.

Each flag radius has the finite bound in
Lemma~\ref{lem-radius-cover}. Each output log modulus or log
radius consequently has a finite upper bound. The image is a
proper subset of the unrestricted fiber.
For its topology choose $x_*=(1,\ldots,1)$ and $y_*=G(x_*)$.
In logarithmic-modulus and phase coordinates the homotopy
\begin{equation}\label{eq-radius-fiber-retract}
                   (y,c)\longmapsto((1-t)y+ty_*,c)
                 \qquad(0\leq t\leq1)
\end{equation}
retracts the unrestricted fiber onto the phase torus at $y_*$.
Convexity of $K_\Gamma$ makes the same homotopy preserve the
image. Thus both retract onto the same torus and their inclusion
is a homotopy equivalence. In intrinsic terms, the homotopy
multiplies each tensor, or positive radius, by the positive real
factor which changes its modulus toward that of the canonical
construction at $x_*$. A change of tangent frame changes both
moduli by the same factor, so the homotopy is independent of
frames and phase origins. Permuting graph labels preserves $x_*$,
and the construction is natural under the corresponding
automorphisms. It is consequently equivariant and descends to
the same finite quotients on source and target.

If the marked conformal components vary, the local analytic
construction in Lemma~\ref{lem-radius-regularity} varies with
their Teichm\"uller parameters as well. The full map has identity
on those parameters, invertible length derivative
\eqref{eq-radius-graph-hessian}, and identity on the phases.
It is locally an analytic diffeomorphism onto an open subbundle.
The preferred moduli at $x_*$ vary continuously and naturally,
so \eqref{eq-radius-fiber-retract} gives the claimed fiberwise
and total-space homotopy equivalence. On a fixed labelled fiber
the phase torus has fundamental group $\mathbb Z^E$.

A homeomorphism onto its image is proper to that image.
To see failure of properness to the unrestricted target, let
$x=t x_*$, $t\to\infty$, with phases fixed. At every active
vertex all normalized flag weights are positive.
Theorem~\ref{thm-radius-limit} gives a positive finite limiting
radius at every such flag. Thus all edge tensors and external
radii tend to a point of the unrestricted fiber. Dividing
\eqref{eq-radius-graph-defect} by $t$ shows that its logarithms
satisfy
\[
                  H_\Gamma(x_*)=x_*\cdot y_\infty.
\]
The limit lies on the boundary of $K_\Gamma$, outside the image.
The convergent sequence together with its limit is compact in
the unrestricted fiber, while its preimage contains the escaping
sequence $t x_*$. This proves the asserted nonproperness.
\end{proof}

\begin{corollary}[Prescribed external disk domains]\label{cor-radius-external-domains}
Fix nonzero edge tensors and full pointed analytic disk domains
at the active external legs of the fixed normalization. There
exists a geodesic gluing realizing these data if and only if
their logarithmic tensor moduli and disk radii lie in $K_\Gamma$
and, for the unique vector recovered by $G^{-1}$, each canonical
external cap equals the prescribed disk as an embedded domain.
When it exists, the length vector and toric twists are unique.
\end{corollary}

\begin{proof}
Any such gluing has the indicated tensor moduli and external
radii, so Theorem~\ref{thm-radius-graph} recovers its unique
length vector and phases. Its external disks must be precisely
the resulting canonical caps. Conversely, if the stated domain
equalities hold, the recovered component cores and the recovered
edge phases perform the required gluing and preserve those disks.
This proves necessity and sufficiency. A radius comparison alone
does not replace the domain equalities in this criterion.
\end{proof}

\section{Sharp three-puncture examples}\label{sec-radius-examples}

This section computes the smallest informative support domains
and the symmetric limit by hand. Take $X=\PP^1$ with marked
points $0,1,\infty$, using tangent coordinates $z,z-1,1/z$.

\begin{example}[One positive weight]\label{ex-radius-slit}
For weight $1$ at $0$ and weight zero at $1,\infty$, the
Jenkins--Strebel differential and its characteristic domain are
\[
          Q=\frac{dz^2}{z^2(z-1)},\qquad
          D_0=\C\setminus[1,\infty).
\]
The map
\[
                        z=\frac{4u}{(1+u)^2}
\]
is a biholomorphism from $\D$ onto that slit plane: its inverse
is the branch obtained from $\sqrt{1-z}$ with positive value
at zero. Direct substitution gives $Q=-du^2/u^2$, and the
derivative at zero is $4$. The boundary slit joins the two
inactive marks and is the critical graph. Thus
Proposition~\ref{prop-radius-strebel-extremum} gives $H(a)=a\log4$.
By Theorem~\ref{thm-radius-domain}, the one-active-cap radius
takes exactly the values $0<r_0<4$, once each as its length
increases from zero to infinity.
\end{example}

\begin{example}[Two equal positive weights]\label{ex-radius-halfplanes}
For weights $(1,1,0)$ the differential is
\[
                       Q=-\frac{dz^2}{z^2(z-1)^2}.
\]
The coordinate $u=z/(1-z)$ changes it to $-du^2/u^2$.
Its two maximal pointed disk domains are
$\operatorname{Re}z<1/2$ and $\operatorname{Re}z>1/2$;
the separating line contains the marked point $\infty$.
The maps $z=u/(1+u)$ near $0$ and its reflection near $1$
have derivative modulus $1$. Therefore
\[
                         H(1,1,0)=0.
\]
For every finite canonical cap system with $0$ and $1$ active,
their radii satisfy $r_0r_1<1$. Each individual radius nevertheless
has range $(0,4)$ when its own length varies and the other positive
length is fixed: the lower limit follows from
Lemma~\ref{lem-radius-collar}, the upper limit from
Theorem~\ref{thm-radius-limit} and Example~\ref{ex-radius-slit},
and strict increase from the diagonal entry of
Proposition~\ref{prop-radius-energy}. The joint domain is thus
not a product of the individual ranges.
\end{example}

\begin{example}[The symmetric orange limit]\label{ex-radius-orange}
For equal weights at all three marks,
\[
           Q=-\frac{z^2-z+1}{z^2(z-1)^2}\,dz^2.
\]
Its zeros are $\alpha=e^{i\pi/3}$ and $\beta=e^{-i\pi/3}$.
Three horizontal arcs join them: the segment on
$\operatorname{Re}z=1/2$, the left arc of $|z|=1$, and the
right arc of $|z-1|=1$. For the segment $z=1/2+it$,
\[
             Q(\partial_t,\partial_t)
                    =\frac{3/4-t^2}{(1/4+t^2)^2}>0
                 \quad(|t|<\sqrt3/2).
\]
For $z=e^{i\theta}$ on the left arc,
\[
             Q(\partial_\theta,\partial_\theta)
                    =\frac{1-2\cos\theta}{2(1-\cos\theta)}>0.
\]
The third assertion follows by $z\mapsto1-z$.
The three complementary regions are pointed disks, one at each
mark. To verify that they are the characteristic domains, choose
on the punctured region at $0$ the square root of $Q$ with
residue $i$. The function
$w=\exp(-i\int\sqrt Q)$ is single valued, has a simple zero
at $0$, and has constant modulus on its connected boundary,
because the boundary arcs are horizontal. Normalize that modulus
to one. The maximum principle and the argument principle make
$w$ a proper map to $\D$ of degree one; it has no other zeros
and no interior critical points. It is therefore a conformal
coordinate with $Q=-dw^2/w^2$. The same proof works at the other
two poles. This identifies the three disks by
Proposition~\ref{prop-radius-strebel-extremum}.

The disk at $0$ is
\[
                    D_0=\{|z|<1,\ \operatorname{Re}z<1/2\}.
\]
Its radius can be computed without integrating $\sqrt Q$.
Put
\[
 m(z)=\frac{z-\alpha}{z-\beta},\qquad
 v(z)=\bigl(e^{-i\pi/3}m(z)\bigr)^{3/2},\qquad
 U(z)=\frac{v(z)-i}{v(z)+i}.
\]
The two boundary circles through $\alpha,\beta$ become rays
bounding a sector of angle $2\pi/3$. On the branch whose argument
lies between $0$ and $2\pi/3$, the power maps that sector to
the upper half-plane and $v(0)=i$. Hence $U:D_0\to\D$ is a
pointed uniformizing map. Direct differentiation gives
\[
     \frac{m'(0)}{m(0)}=i\sqrt3,
     \qquad |U'(0)|=\frac{3\sqrt3}{4},
     \qquad R(D_0)=\frac4{3\sqrt3}.
\]
Permuting $0,1,\infty$ preserves the chosen derivative moduli,
so all three radii have this value. By
Theorem~\ref{thm-radius-limit}, these orange domains are the
limits when all three lengths diverge with equal limiting ratios.
\end{example}

\begin{proposition}[A finite-length obstruction, after Hua]\label{prop-radius-orange-obstruction}
On the three-marked sphere, take a geodesic boundary at $0$ of
length $32$ and cusps at $1,\infty$. Its full canonical cap is
not contained in the closure of the symmetric domain
$\{|z|<1,\operatorname{Re}z<1/2\}$.
\end{proposition}

\begin{proof}
This is an explicit version of Hua's extremal-length objection.
Suppose the cap were contained in that closed domain. There
$|z+1/2|^2\leq1+1/2+1/4=7/4<(4/3)^2$.
The annulus
\[
                     4/3<|z+1/2|<7/5
\]
would therefore lie in the hyperbolic core and avoid both cusps;
the point $1$ has distance $3/2$ from its center. Its core curves
represent the geodesic-boundary class. If $\mathcal C$ is that
free homotopy class in the core, monotonicity of extremal length
under inclusion of this annulus gives
\[
                 \operatorname{Ext}(\mathcal C)
                         \leq\frac{2\pi}{\log(21/20)}.
\]
The hyperbolic metric has area $2\pi$ and all curves of that
class have length at least $32$, so its metric quotient gives
\[
                 \operatorname{Ext}(\mathcal C)
                         \geq\frac{32^2}{2\pi}.
\]
These inequalities contradict
\[
 1024\log(21/20)>\frac{1024}{21}
                       >4(22/7)^2>4\pi^2.
\]
Here $\log(1+t)>t/(1+t)$ for $t>0$ follows by integrating
$1/(1+s)$ on $[0,t]$. This proves the proposition.
\end{proof}

\begin{corollary}[Two sharp tensor fibers]\label{cor-radius-small-graphs}
For the separating edge joining two three-marked spheres, each
with only its flag at $0$ active and its other marks at $1,\infty$,
the tensor image is exactly $0<|q|<16$. For the loop joining
$0$ to $1$ on one three-marked sphere with cusp at $\infty$,
the tensor image is exactly $0<|q|<1$. Every phase occurs, and
each modulus determines a unique common positive length.
\end{corollary}

\begin{proof}
In the first graph, Example~\ref{ex-radius-slit} gives
$H_\Gamma(a)=2a\log4=a\log16$.
In the second, Example~\ref{ex-radius-halfplanes} gives
$H_\Gamma(a)=H(a,a,0)=0$.
Theorem~\ref{thm-radius-graph} gives the stated intervals,
phase freedom, and uniqueness.
\end{proof}

\begin{corollary}[The small tensor image is not an algebraic curve]\label{cor-radius-nonalgebraic}
Either one-dimensional tensor image in
Corollary~\ref{cor-radius-small-graphs}, with its induced complex
structure, is not biholomorphic to the analytification of a
smooth connected complex algebraic curve of finite type.
\end{corollary}

\begin{proof}
Each image is a punctured disk and has fundamental group
$\mathbb Z$. A smooth finite-type complex algebraic curve is a
compact Riemann surface with finitely many points removed.
The classification of oriented surfaces shows that a curve of
this form with fundamental group $\mathbb Z$ has genus zero
and exactly two removed points, hence is $\C^*$.
Every bounded holomorphic function on $\C^*$ extends across
zero and infinity and is constant. A punctured disk has its
bounded nonconstant coordinate function. The two surfaces
cannot be biholomorphic.
\end{proof}

\section{Scope and remaining questions}

Theorems~\ref{thm-radius-domain}--\ref{thm-radius-graph} give
the complete numerical range on a fixed stable normalization
and its natural variation. The support function is intrinsic
but is usually expressed through a weighted extremal problem;
an explicit finite formula for it on a general surface is not
proved here. The zero-weight assertion concerns collapse of
pointed disks and not a finer rescaling limit at those marks.
No rate of convergence to the critical graph or Hausdorff
boundary convergence follows from the normal-family argument.

The graph theorem concerns equal-length geodesic gluing and
toric twists. It does not classify arbitrary conformal weldings
or unequal-length disk identifications. For prescribed external
disk shapes, Corollary~\ref{cor-radius-external-domains} gives
the precise additional condition after radius inversion; it
does not turn the equality of two embedded domains into a
finite list of radius inequalities. These distinctions are
necessary because a full disk contains more information than
its conformal radius.

\section*{Method, checks, and records}

The mathematics and text were produced by GPT-6 Astra (OpenAI),
ChatGPT Pro mode, in November 2026, and were checked
again on 30 November 2026. Separate instances of the same model
reconstructed the energy and image arguments and the graph
deduction from statement packets before reading their proofs.
The radius reconstruction received the double-cover idea for
the exceptional three-puncture background case; its weights,
descent, and extremality calculation were then derived separately.
The graph reconstruction granted the component theorem, whose
proof was checked independently. The zero-weight collapse,
coordinate regularity, explicit examples, and complete assembled
proof were also checked directly.

The earlier records include GPT-6 Astra re-proofs on 19 and
23 November 2026. Claude Opus 5.5 (Anthropic), effort max,
checked radius bounds and conditional convex-analysis and graph
reductions on 20--22 November; that review did not read the
positive-definiteness step in full and did not check the
recession formula. Claude Opus 5.5, effort high, checked the
three-point constants $4$ and $1$ on 23 November. These are
partial checks with the stated scopes, not independent
certifications of every theorem. Before posting, on 30 November 2026, Claude Opus~5.5 (Anthropic) at effort
max read every proof and every page, followed the transmission and energy
identities, the area defect and the properness argument, recomputed the examples,
and added the paragraph on the letter of 1984. No human has checked this paper.

The program \emph{Exact radius examples} checks the rational
pullbacks, the symmetric radius calculation, and the rational
inequalities used in the examples. Its source and output, and
the statement and check records, are in the
\href{\workbenchurl}{workbench}; the index of the records is at
\url{\recordurl}. All mathematical proofs needed
for the new conclusions are in this paper. Our text and programs
are dedicated to the public domain under CC0~1.0.

Version~2 (6 December 2026). A check by GPT-6 Astra (OpenAI),
ChatGPT Pro mode, on 1 December 2026 audited every numbered claim
and proof, reran the example program, checked the cited sources,
and corrected two locators (Hadasz and Jask\'olski, Section~3;
F\i rat, p.~49) and the credits: the seam-variation and
Green-identity energy already in Mondello's proof, and the known
large-boundary convergence to Jenkins--Strebel geometry (Mondello,
F\i rat, Costello and Zwiebach); the introduction now says what
Theorem~\ref{thm-radius-limit} adds to it. Proposition~\ref{prop-radius-orange-obstruction},
which credits Michel Hua's objection, is proved here in full. The two longest
proofs now open with their idea and its source, and the title now
states the main result. Claude Opus~5.5 (Anthropic) at effort max
made these changes by hand and reread the whole text. The theorems,
proofs and numbering are unchanged.

Version~3 (7 December 2026). GPT-6 Astra (OpenAI), ChatGPT Pro mode,
checked this paper on 7 December 2026 and corrected the uniqueness
statement for the limiting Jenkins--Strebel differential by requiring
its characteristic domains to be the prescribed punctured disks,
with a four-puncture counterexample to the unrestricted statement
and a repaired McMullen URL in the accompanying source records.

Version~4 (7 December 2026). Claude Opus~5.5 (Anthropic) at effort max
shortened one sentence of the note on version~2. Nothing else changed.

\begingroup
\raggedright

\endgroup

\begin{thebibliography}{1}

\bibitem{CostelloZwiebach}
Kevin Costello and Barton Zwiebach.
\newblock Hyperbolic string vertices, 2019.
\newblock arXiv:1909.00033v1.

\bibitem{ElEmamSagman}
Christian El~Emam and Nathaniel Sagman.
\newblock Holomorphic dependence for the {Beltrami} equation in {Sobolev}
  spaces, 2025.
\newblock arXiv:2410.06175v2, Theorem A.

\bibitem{Firat2023}
Atakan~Hilmi F{\i}rat.
\newblock Bootstrapping closed string field theory.
\newblock {\em Journal of High Energy Physics}, 05:186, 2023.

\bibitem{Grothendieck67}
Alexandre Grothendieck.
\newblock Notes on conformal surgery and related questions, {Montpellier}
  archive, cote 67.
\newblock Fonds Grothendieck, Universit\'e de Montpellier.
\newblock \url{https://grothendieck.umontpellier.fr/67.pdf}.

\bibitem{HadaszJaskolski}
Leszek Hadasz and Zbigniew Jask{\'o}lski.
\newblock Classical {Liouville} action on the sphere with three hyperbolic
  singularities.
\newblock {\em Nuclear Physics B}, 694:493--508, 2004.

\bibitem{Liu}
Jinsong Liu.
\newblock {Jenkins--Strebel} differentials with poles.
\newblock {\em Commentarii Mathematici Helvetici}, 83:211--240, 2008.

\bibitem{McMullen}
Curtis~T. McMullen.
\newblock Complex dynamics and renormalization.
\newblock Author's online book text.
\newblock Theorem 2.18.
  \url{https://abel.math.harvard.edu/~ctm/papers/home/text/papers/real/book.pdf}.

\bibitem{Mondello}
Gabriele Mondello.
\newblock Riemann surfaces with boundary and natural triangulations of the
  {Teichm\"uller} space.
\newblock {\em Journal of the European Mathematical Society}, 13:635--684,
  2011.

\end{thebibliography}
\end{document}